\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1in,headsep=.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm,libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdfauthor={Josh Winters},pdftitle={Tripod domination on the product of a real tree and Euclidean space},pdfsubject={real tree, Gaussian width, submodularity, tripod cover},pdfkeywords={real tree, Gaussian width, submodularity, tripod cover}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\diam}{\operatorname{diam}}

\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{floorleft}{230A}\mapdelimiter{floorright}{230B}
  \mapdelimiter{ceilingleft}{2308}\mapdelimiter{ceilingright}{2309}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
  \mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[Tripod domination on tree products]{Tripod domination on the product\\ of a real tree and Euclidean space}
\author{Josh Winters}
\address{FriendMachine}
\date{29 December 2026}
\subjclass[2020]{Primary 51K05. Secondary 05C12, 52A40.}
\keywords{real tree, Gaussian width, submodularity, tripod cover}
\begin{abstract}
For a finite configuration in the Euclidean product of a real
tree and a Euclidean space, we bound the cost of covering all
pairwise distances by sums of three-point pseudometrics. Our
bound is a Gaussian average of quadratic maxima on the tree.
For positive Euclidean dimension this average is minimal among
convex, intersecting submodular prices satisfying our flat and
tangent rules. The local assumptions include dependence on ratios
of heights to radii and quasiconcavity of the gain from deleting
one ray. The covering argument uses an
inequality on the cube and a simultaneous allocation of mass to
subtrees. The minimality proof varies a concave majorant of the
projected heights until the edges of bounded slope form a path.
An application to a tensor spectral point requires a compatible
extension of its prices.
\end{abstract}
\maketitle

\section{A comparison through random projections}
A tree distance is a sum of cut distances. The Euclidean product
of a tree and a line instead takes the square root of a sum of
squares. We ask how to control all pairs in this product by a
single distribution of three-point distances. We introduce a cost
with two interpretations. On the graph side it comes from optimizing
a linear functional plus a quadratic on the tree. On the price side
it is an integral of one-dimensional variational problems. Both
arguments use the same random scale, the length of a three-dimensional
Gaussian.

On a finite nonempty set $V$, write $\Delta$ for its probability simplex.
For a symmetric nonnegative table $D$ with zero diagonal and
nonnegative edge weights $W$, put
\[
 Z(D)=\max_{p\in\Delta}2p^\top Dp,\qquad W:D=\sum_{i<j} W_{ij}D_{ij}.
\]
A \emph{tripod} is a pseudometric obtained by assigning the labels
in $V$ to at most three points of a metric space.
Its distances between distinct blocks $i,j$ have the form $a_i+a_j$
with nonnegative arms. Indeed, for three points take
$a_i=(d_{ij}+d_{ik}-d_{jk})/2$. Two points give a cut.
Define
\[
 L_3(W)=\max_{T\ \mathrm{tripod},\, Z(T)\le1}W:T .
\]
The maximum exists since $Z$ bounds every entry by testing two
equal masses and there are only finitely many partitions.
We also write $w\cdot D$ for the unordered edge sum.
Let $T$ be a real tree, so each pair is joined by a unique arc,
isometric to an interval. Let $E=\R^d$. For a finite list
$(y_i,x_i)\in T\times E$ write $h_{ij}=d_T(y_i,y_j)$ and
$D_{ij}=(h_{ij}^2+\|x_i-x_j\|^2)^{1/2}$. Define
\[
 B_h(t,s)=\max_{p\in\Delta}\left(p\cdot t+\frac{s}{2}p^\top h p\right),
 \qquad
 \mathcal U(h,x)=\sqrt{2\pi}\,\E_{g,R}B_h((g\cdot x_i)_i,R),
 \tag{1}
\]
where $g$ is standard Gaussian in $E$ and $R\sim\chi_3$ independently.
Here $\chi_j$ is the law of the length of a standard $j$-dimensional
Gaussian. The maximum is bounded in absolute value by
$\|t\|_\infty+s\diam(h)/2$ for $s\ge0$.

\begin{theorem}\label{main}
For all nonnegative weights $w$,
\[
             w:D\le L_3(w)\,\mathcal U(h,x).
\]
\end{theorem}

Equivalently a
finite sum of tripods of total cost at most $\mathcal U$ dominates
$D$ entrywise. Indeed the convex hull of tripods of cost at most one
is compact, and a separating functional from its downward closure
has nonnegative coordinates. For zero cost the inequality forces every entry to be
zero by testing one edge. At $d=0$ we recover $\mathcal U=Z(h)$ since
$\E R=2\sqrt{2/\pi}$. At a single tree point we recover the
Gaussian width of the Euclidean marks in the normalization below.

For two marks the intermediate bound is exact, including when both
factors contribute. If $U$ is uniform on $[-1,1]$, then
\[
 B_h(t,s)=\E_U\max(t_1+s h_{12}U,t_2).
\]
Indeed choosing the first term on the upper fraction $p$ of the
interval contributes the noise term $s h_{12}p(1-p)$, and optimizing
$p$ selects the larger term pointwise. With $s=R$, the product
$RU$ is standard normal by projecting a three-dimensional Gaussian.
Thus the expected maximum is the mean positive part of a centered
Gaussian of standard deviation $D_{12}$, giving $\mathcal U=D_{12}$.

The second result, Theorem~\ref{price}, characterizes this same
$\mathcal U$ as the least price satisfying four set and tangent
conditions. We prove the lower bound on prices in Sections~6--12
and verify attainment in Section~\ref{model}.

\subsection*{Conditional tensor interpretation}
In connection with Zhou's question \cite[Problem~8.2]{Zhou}, we
take the following external inputs. By \cite[Proposition~3]{Wang}
the asymptotic rank exponent of a weighted graph tensor over a
fixed field is the supremum of scores $w:D$ over its normalized
spectral wire tables. A wire is a binary label shared by two
sites. Its price is the base-two logarithm of the value of that
tensor at the spectral point. A common label on all sites has
normalized price one. For the interpretation of $L_3$ as a lower
bound on the exponent we assume the exact rectangular matrix
multiplication exponent \cite{Rectangular} in the rank formulation
of \cite[(2.5)--(2.7) and Lemma~1]{Wang}, with dimension
$2^{\lfloor t w_{ij}\rfloor}$ on edge $ij$ and base-two log rank
divided by $t$. This includes the value $9/4$ for the unit triangle.
The upper bound in \cite[Proposition~6.2]{ZhouCP} alone would
not imply the lower bound.
If a particular wire table equals the product distances $D_{ij}$
above and its shared price extends to a rule as in
Theorem~\ref{price} with $\delta$ at most one on the marks, then
$w:D\le L_3(w)$. We have no general extension theorem. An isometric
embedding alone supplies no ambient price.

The tree case of the finite bound is contained in
\cite[Theorem~4]{Wang}, which allows a sum of two tree distances.
Here the product uses the Euclidean norm. Our starting estimate
(C3) also follows from their tree bound applied to stars. We give a
direct proof, using the intersecting-pairs observation in
\cite[proof of Theorem~4]{Wang} and the star argument of \cite{Star}.
For the price argument we isolate the tangent and threshold inputs
motivated by \cite[\S\S5, 8, 9]{YG}. Their universal problem
optimizes over tensor formats. We keep the individual edge weights
throughout.

\section{An inequality on the cube}
In Sections~2 and~3 symbols for scalar coordinates and matrices
are local, independent of the marks in Section~1. Suppose $L_3(w)\le1$ and put
$d_i=\sum_jw_{ij}\le1$, by the cut at $i$.

Write
\[
 u_i=\sqrt{1-d_i},\qquad m_i=1-u_i .
\]
For \textbf{every partition} of the vertices, the contracted graph
satisfies
\[
                         \sum_i m_i\le 2, \tag{C3}
\]
using the contracted degrees and discarding loops. Pullback of any
tripod shows that contraction preserves the bound $L_3\le1$.

We prove (C3) by induction on the number $n$ of blocks. It is
immediate for $n\le2$. Suppose $\sum u_i<n-2$ and interpolate
toward all ones to obtain $u_i\le v_i\le1$, all $v_i>0$, with
$\sum v_i=n-2$. Put $p_i=(1-v_i)/2$, so $\sum p_i=1$.
Compare the edge weights with $4p_i p_j$. Write
\[
 e_{ij}=w_{ij}-4p_i p_j,\quad
 e_i=\sum_{j\ne i}e_{ij}=v_i^2-u_i^2\ge0,\qquad \sum_i e_i>0.
\]
For $n=3$ the tripod with arms $1/v_i$ has quadratic maximum
$\sum_i1/v_i-1$ at $p$, by maximizing
$\sum_i4p_i(1-p_i)/v_i$. Its graph score is larger by
$\sum_i e_i/v_i$, a contradiction.

Let $n\ge4$. Whenever $p_i+p_j\le1/2$, contracting $i,j$ and
using induction shows that the square root of one minus their
merged degree is at least $v_i+v_j-1$. Indeed the other roots
are $u_k\le v_k$ and the sum must be at least $n-3$.
The comparison weights give that merged degree exactly
$1-(v_i+v_j-1)^2$. Subtracting yields
\[
             2e_{ij}\ge e_i+e_j \qquad(p_i+p_j\le1/2).
\]
If all pairs at one index $i$ obey this inequality, summing gives
$2e_i\ge(n-2)e_i+\sum_j e_j$, impossible. Thus pairs of mass
greater than $1/2$ meet every index. They intersect each other,
so must have a common index $c$. Indeed two intersecting pairs
and a third avoiding their intersection form a triangle, and any
pair meeting all three lies in it, leaving an unused index.
Now sum over all pairs avoiding $c$. This gives
\[
    \sum_{i\ne c}e_i-e_c
      =2\sum_{i<j,\ i,j\ne c} e_{ij}
      \ge(n-2)\sum_{i\ne c}e_i ,
\]
again impossible. This proves (C3) without any tree theorem.

\textbf{Cube inequality.} For every $y\in[-1,1]^V$,
\[
 \boxed{\quad
 \sum_{i<j}w_{ij}(1-y_i y_j)+\frac12\sum_i m_i^2(1-y_i^2)\le2 .
 \quad} \tag{C4}
\]
Equivalently, with $Q_{ii}=m_i^2$ and $Q_{ij}=w_{ij}$ for $i\ne j$,
the residual is $2-\sum_i m_i+\frac12 y^TQy$. This uses
$d_i=2m_i-m_i^2$.

Minimize the residual on the cube. Let $I_0$ be the coordinates
strictly between the bounds. Aggregate the $+1$ and $-1$
coordinates into two anchors $A,B$, omitting empty classes or
treating them as isolated. The residual is unchanged by this
aggregation in (C4). From now on let $y,m,Q$ denote the restrictions
to $I_0$. Write $P_i=w_{iA}$, $P_i^-=w_{iB}$, $W=w_{AB}$. If
$M=\sum_{i\in I_0}m_i=0$, all interior vertices are isolated, so
the assertion is a cut test. Otherwise put $\mathcal{R}=2-M$. Aggregation preserves the
residual for every variation of the interior coordinates that
leaves the anchors fixed. Our point therefore still minimizes
the restricted problem. Its first and second variations give
\[
                 Q\succeq0,\qquad Qy+P-P^-=0. \tag{C5}
\]
In particular $\mathcal{N}=mm^T-Q$ is entrywise nonnegative by the two by
two principal minors. Set $L=\frac12\mathbf1^T \mathcal{N}\mathbf1$.
The row sums of $Q$ are $2m_i-P_i-P_i^-$, giving
\[
 \sum_i(P_i+P_i^-)=M\mathcal{R}+2L,\qquad
 \Delta_*=d_A-d_B=-\mathbf1^TQy,\qquad
 |\Delta_*|\le\mathbf1^TQ\mathbf1\le M^2. \tag{C6}
\]
The last bound uses nonnegativity of the entries of $Q$.

By (C3) on the aggregated graph, $z=m_A+m_B\le \mathcal{R}$. Since
$\Delta_*=(m_A-m_B)(2-z)$,
\[
 \begin{aligned}
 2W+M\mathcal{R}+2L=d_A+d_B
 &=2z-\frac{z^2}{2}-\frac{\Delta_*^2}{2(2-z)^2}\\
 &\le 2\mathcal{R}-\frac{\mathcal{R}^2}{2}-\frac{\Delta_*^2}{2M^2}.
 \end{aligned}
\]
The expression increases weakly up to $\mathcal{R}$ since
$(2-z)^4\ge M^4\ge\Delta_*^2$. Hence
\[
                       4W+4L+\Delta_*^2/M^2\le \mathcal{R}^2. \tag{C7}
\]
With $a=m^Ty/M\in[-1,1]$,
\[
 y^TQy-\Delta_*^2/M^2
  =-y^T\mathcal{N}y+2a\mathbf1^T\mathcal{N}y-(\mathbf1^T\mathcal{N}y)^2/M^2\le 2L .
\]
Indeed $-y_i y_j+a(y_i+y_j)\le1$ by checking $a=\pm1$.
Finally (C4) has residual
\[
 2-2W-M-\tfrac12\sum_i(P_i+P_i^-)-\tfrac12 y^TQy
      =\mathcal{R}^2/2-2W-L-\tfrac12 y^TQy\ge0 .
\]
For this expansion, the linear term from the anchors is
$(P-P^-)^T y=-y^TQy$. This proves (C4), including singular
minima. No positive semidefiniteness of the full matrix was required.

\section{The uniform interval inequality}\label{interval}

For $X$ uniform on $[-1,1]$, let
\[
 \psi_X(t,a)=\mathbb E|t+aX|,\qquad
 e_X(t,a)=\mathbb E(|t+aX|-1)_+
         =\frac{\psi_X(t+1,a)+\psi_X(t-1,a)}2-1 .
\]
For $t_i\in\mathbb R$ and $a_i\ge0$ define
\[
 D^X_{ij}=\min_{|z|\le1}\big(\psi_X(t_i-z,a_i)+\psi_X(t_j-z,a_j)\big).
\]
Omit subscripts on the functions. We prove
\[
                         \sum_{i<j}w_{ij}D^X_{ij}
                                \le 2+\sum_i e(t_i,a_i). \tag{C8}
\]
Here $\psi(t,a)=|t|$ for $|t|\ge a$ and
$\psi(t,a)=(a^2+t^2)/(2a)$ for $|t|\le a$ with $a>0$.

\textbf{Reduction to intervals covering both endpoints.}
Each $D^X_{ij}$ is jointly convex in the parameters. In fact one
can interpolate minimizing $z$'s and use convexity of $\psi$.
An interval $[t-a,t+a]$ lying wholly above $1$ may be replaced
by the anchor $(1,0)$. Its cost to any $z\in[-1,1]$ decreases
by $t-1=e(t,a)$, and $d_i\le1$, so the residual of (C8) cannot
increase. The negative case follows by reflection. When the
interval lies in $[-1,1]$, its parameters are in the triangle
with vertices $(1,0),(-1,0),(0,1)$, throughout which $e=0$.
Convexity bounds the score by interpolation from these cases.

If $-1<t-a<1<t+a$, put $\lambda=(1-t+a)/2\in(0,1)$. Interpolate
from $(1,0)$ with weight $\lambda$ on
$(1+(t-1)/\lambda,a/\lambda)$, whose interval begins at $-1$
and ends above $1$. On that line segment $e$ is affine, since
$e(t,a)=(t+a-1)^2/(4a)$ there away from the anchor.
Reflection handles the other case. Thus one label at a time it
suffices to use anchors or $a_i\ge1+|t_i|$. Indeed each segment
has affine excess and convex score, so its residual is concave.
Intervals already covering both endpoints meet the latter bound.

\textbf{Estimate.} Write $I_0$ for the nonanchor labels. For these set
\[
 x_i=1/a_i,\qquad y_i=t_i/a_i,\qquad C_i=(1+y_i^2)/(2x_i).
\]
Then $0<x_i\le1$, $|y_i|\le1-x_i$ and
\[
 \psi(t_i-z,a_i)=C_i-y_i z+x_i z^2/2\quad(|z|\le1),
 \qquad e_i=C_i+x_i/2-1 .
\]
For anchors put $y_i=t_i=\pm1$ and $e_i=0$. Distances between
anchors are $1-y_i y_j$. A distance between a nonanchor $i$ and
an anchor $j$ is $1-y_i y_j+e_i$, since $\psi$ is 1-Lipschitz
in the first argument. Moving $z$ away from $t_j$ costs
$|z-t_j|$ at the anchor and can save at most that at $i$.

For two nonanchors set $s=|y_i+y_j|$ and $X_0=x_i+x_j$. Then
\[
 D^X_{ij}=C_i+C_j-\frac12
 \begin{cases}
   s^2/X_0 & s\le X_0,\\
   2s-X_0 & s\ge X_0 .
 \end{cases}
\]
In both cases the quantity following the factor $1/2$ is at least
\[
               2y_i y_j+(1-x_i)y_i^2+(1-x_j)y_j^2
                  = s^2-x_i y_i^2-x_j y_j^2 . \tag{C9}
\]
For $s\le X_0$ use
$x_i y_i^2+x_j y_j^2\ge x_i x_j s^2/X_0$ by Cauchy, and
$1+x_i x_j-X_0=(1-x_i)(1-x_j)\ge0$. For $s\ge X_0$ we need
$s(2-s)\ge\sum_{k=i,j} x_k(1-y_k^2)$. If $s\le1$, the right
side is at most $X_0\le s$. If $s\ge1$, both $|y_k|\ge s-1$,
and $X_0\le 2-s\le1$. The right side is then at most
$X_0(1-(s-1)^2)\le s(2-s)$.

Let $d'_i$ be the degree to nonanchors only,
$g_i=1-(d_i-d'_i)$ and $r_i=1-d_i=u_i^2$.
Thus $d'_i=g_i-r_i$. Substituting (C9), the residual in (C8) is
at least
\[
 2-\sum_{i<j} w_{ij}(1-y_i y_j)+\sum_{i\in I_0} G_i,\qquad
 G_i=\frac12\left[(r_i-g_i x_i)\frac{1-x_i}{x_i}+
                 \left(\frac{r_i}{x_i}+d'_i(1-x_i)\right)y_i^2\right].
\]
Indeed each nonanchor contributes $g_i e_i$ after accounting
for anchor edges. Each incidence to another nonanchor then
subtracts $C_i-1/2-(1-x_i)y_i^2/2$ times its weight.
By (C4) it suffices that $G_i+m_i^2(1-y_i^2)/2\ge0$. This follows
from the exact identity
\[
 \begin{aligned}
  2x_i\big(G_i+m_i^2(1-y_i^2)/2\big)
   &=(1-y_i^2)\big((u_i-x_i)^2+(1-g_i)x_i(1-x_i)\big)\\
   &\quad+y_i^2 u_i^2\big(1+(1-x_i)^2\big).
 \end{aligned} \tag{C10}
\]
This proves (C8).

\section{Uniform projections and two probability laws}\label{uniform}

Let $h$ be any tree distance table, with marked vertices and edge
lengths $\ell_e\ge0$. Write $S_e$ for the marked labels on either
shore. For real heights $t_i$ and scale $\lambda>0$ set
\[
 \begin{aligned}
 B(t,\lambda)
  &=\max_{p\in\Delta}\left\{p\cdot t+
                 \lambda\sum_e\ell_e p(S_e)(1-p(S_e))\right\}\\
  &=\max_{p\in\Delta}\left\{p\cdot t+
                                      \lambda p^T h p/2\right\},\\
 A_{ij}&=\mathbb E|t_i-t_j+\lambda h_{ij}U|,
                             \qquad U\sim{\rm Unif}[-1,1].
 \end{aligned}
\]
We claim
\[
            w\cdot A\le L_3(w)[B(t,\lambda)+B(-t,\lambda)]. \tag{U2}
\]
Normalize $L_3(w)=1$, the zero graph being immediate. Put
$I(p)=p(1-p)$, the upper tail integral
$\int_{1-2p}^1 u\,du/2$ of $U$, and
$J(c)=I((1+c)/2)=(1-c^2)/4$. For $a\ge0$,
\[
 \psi(t,a)=\mathbb E|t+aU|=\max_{|c|\le1}(ct+2aJ(c)).
\]
Choose maximizing $c_{ij}=-c_{ji}$ for the pair entries of $A$.
Put $b_i=\sum_jw_{ij}c_{ij}$. For a cut $S$ let $b=b(S)$,
$d=w(\partial S)$ and $H=\sum_{\partial S}w_{ij}J(c_{ij})$.
Write $\rho(S)$ for the least $m\in[|b|,d]$ satisfying
\[
               I((m+b)/2)+I((m-b)/2)\ge2H . \tag{U3}
\]
Here $d\le1$ by the cut bound. Jensen with extra weight $1-d$ at
zero in each average gives feasibility at $d$. By concavity and
symmetry the full feasible interval on $[|b|,2-|b|]$ is
$[\rho(S),2-\rho(S)]$.

From this point through the tree packing argument $m$ denotes
a mass variable, unrelated to the degree quantities $m_i$ of
Section~2. Write $m(S)$ and $b(S)$ for sums on the indicated shore.
In particular $\rho(S^c)=\rho(S)$ by changing the sign of $b$,
and $\rho$ cannot decrease when $H$ increases at fixed $b,d$.

For any such graph and \textbf{any} antisymmetric $c$ valued in $[-1,1]$,
\[
                      \sum_i \rho(\{i\})\le2. \tag{U4}
\]
To see this write $e(t,a)=\mathbb E(|t+aU|-1)_+$.
For one row the exact identity is
\[
         \rho=\sup_{t\in\mathbb R,\ a\ge0}(tb+2aH-e(t,a)).
\]
Indeed $e$ is the maximum of
$t(p-q)+a(I(p)+I(q))-p-q$ over $p,q\in[0,1]$,
by evaluating the two positive parts separately. Taking
$p,q=(\rho\pm b)/2$ proves the upper bound. If $\rho=|b|$ use
$a=0$ and $t=\operatorname{sign}(b)$. Otherwise for
$|b|<m<\rho$ use $a=1/(1-m),\ t=ab$. Now $p,q=(m\pm b)/2$
maximize the expression for $e$ by differentiation, and the
expression for $\rho$ is at least $m$ by failure of (U3).
Take $m\uparrow\rho$. Summing the dual expressions, each edge term
is at most $w_{ij}\psi(t_i-t_j,a_i+a_j)$. This is bounded by the
weight times the minimum over $z\in[-1,1]$ of
$\psi(t_i-z,a_i)+\psi(t_j-z,a_j)$, by coupling the two signs of
the same noise. Inequality (C8) of Section~\ref{interval} proves (U4).

Prune to the subtree spanned by the marks. Subdivide the tree as needed and attach marked leaves by zero-length
edges so all marks are distinct vertices. Impose mass at least
$\rho(S)$ on both vertex shores of each positive tree edge, reading
$S$ on the original marks. Also impose the singleton demands on
the marked leaves. Any pairwise disjoint collection has total demand
at most two. Contract each selected label set in the graph, leaving
others as singletons. Pullback gives $L_3\le1$. Average the
incidences across the contracted edges with their edge weights.
This preserves $b,d$ at each selected cut, and $H$ can only increase
by concavity of $J$. Thus (U4) applies, with the same proof at $L_3\le1$.
Empty label sets have zero demand.

Let $\mathcal C$ be the finite family of these connected vertex
sets, with demands $r_X$ for $X\in\mathcal C$. The minimum mass
needed and the dual packing problem are
\[
 \begin{aligned}
 &\min\left\{\sum_v m_v:m_v\ge0,\quad
                   \sum_{v\in X}m_v\ge r_X\quad(X\in\mathcal C)\right\},\\
 &\max\left\{\sum_X r_X a_X:a_X\ge0,\quad
                   \sum_{X\ni v} a_X\le1\quad(\text{all }v)\right\}.
 \end{aligned}
\]
Root the tree and order the subtrees by increasing depth of
their top vertex, the vertex nearest the root. If an earlier
$Y$ meets $X$ at $z$, both tops lie on the path from the root
to $z$. Thus the top of $X$ lies between the top of $Y$ and
$z$, hence belongs to $Y$.

For each $X$ in order choose a measurable subset of $[0,1]$
of length $a_X$ disjoint from the sets already chosen for all
earlier intersecting subtrees. The dual constraint at its top
guarantees room. At a uniform point of the interval the selected
subtrees are disjoint, so their demand sum is at most two.
Averaging gives the same bound for the dual objective. Finite
linear programming duality supplies vertex masses meeting every
demand, and unused mass can be placed anywhere to reach two.

The laws $p_v^\pm=(m_v\pm b_v)/2$ use zero $b_v$ at unmarked
vertices. They satisfy (U3) on every positive edge. We can use these
laws even though $B$ only allows original marks. Every unmarked vertex lies on a
path between two marks. Give it the linear interpolation of their
heights, using the same choice for both signs. The linear terms
there cancel since $b_v=0$. Rounding it to the
two ends with these probabilities preserves the linear term and
cannot decrease the quadratic by convexity of distance in each
argument, using independent rounding of the two samples. Zero
length coincidences can use any coincident mark. Thus summing the
two objectives gives at least
\[
        \sum_i b_i t_i+2\lambda\sum_e\ell_e H(S_e)=w\cdot A .
\]
This proves (U2), including when the transverse distance vanishes.

For an edge with shore $S$ the lifted laws have total masses
$(m(S)\pm b(S))/2$ there. The two demands on opposite shores
give precisely the interval in (U3), and the leaf bounds ensure
nonnegativity. This explains why the same allocation can handle
all tree edges.

Apply (U2) with $t_i=g\cdot x_i$ and $\lambda=R$ from (1).
Since a coordinate of a uniform direction on the two-sphere is
uniform on $[-1,1]$, $RU$ is standard normal independent of $g$.
The expectation of $A_{ij}$ is therefore $\sqrt{2/\pi}\,D_{ij}$.
The right side averages to $2 L_3(w)\E B_h(t,R)$ by symmetry,
proving Theorem~\ref{main}.

\section{The price assumptions}\label{axioms}
Henceforth $d\ge1$. By a price we mean a real function on
nonempty finite subsets of the full product. Here are all the
hypotheses on it.

\noindent\textbf{(H1) Set and flat rules.} The price $\delta$
is monotone and intersecting submodular, meaning
$\delta(A\cup B)+\delta(A\cap B)\le\delta(A)+\delta(B)$ when
$A\cap B\ne\varnothing$. For any list moving simultaneously on
constant-speed geodesics the price is convex in the common
parameter, including coincidences. On finite subsets $K$ of convex
Euclidean patches (including a segment times $E$) we assume the flat formula
\[
 \delta(K)=W(K)=\sqrt{2\pi}\,\E h_K(g),\qquad h_K(x)=\sup_{z\in K}x\cdot z
\]
using standard Gaussian $g$ in the ambient flat. A convex Euclidean
patch is a convex subset isometric to a convex subset of a
Euclidean space.
In particular a pair costs its distance. Adjoining a point on a
joining segment is free by moving a duplicate from one endpoint
to the other.

\noindent\textbf{(H2) Radial limit.} For every finite list take
its spanned tree with vertices at all marks and branch points.
At each vertex of the finite spanned
tree, with the Euclidean origin chosen freely, assume there is a tangent price
$\delta_o$ on the incident rays times $E$. Precisely, realize a
fixed list $F$ there at scale $\epsilon$ about the chosen origin $o$
by multiplying each ray distance and Euclidean coordinate by
$\epsilon$. For small enough $\epsilon$ the scaled list $F_\epsilon$
is in the product. We require
$\delta_o(F)=\lim_{\epsilon\downarrow0}\delta(F_\epsilon)/\epsilon$.
Only pointwise convergence for each fixed list is required.
For the test below the tangent price is convex in the displacement
$r$ as a pointwise limit of convex functions, on every bounded
interval about zero. Its finite right derivative thus exists.

\noindent\textbf{(H3) Threshold dependence.} For every sublist
of distinct incident rays perform the following experiment.
Split $E$ as a height coordinate and $m=d-1$ other orthonormal coordinates.
Choose a bounded rectangular box $B=\prod_j[l_j,h_j]$ of positive
volume in the latter space, with no constraints for $m=0$. At the
center put marks at $(-h_j,e_j),(l_j,-e_j),(-1,0)$, and the origin.
On each selected ray $i$ put one mark at radius $\ell_i>0$ with
Euclidean coordinates $(a_i,0)$. The right derivative of tangent
price on adding a center mark at $(r,0)$ as $r$ increases from zero
is a function $P_B(u)$ of $u_i=-a_i/\ell_i$ and the indicated
rays and box. Both orientations of the height coordinate are allowed.
Dependence only through these ratios is an assumption beyond
homogeneity.

\noindent\textbf{(H4) Deletion.} For every such list and sublist
these functions are continuous and nonnegative. They cannot
increase when a constraint is adjoined. On deleting a ray the gain
has convex strict superlevel sets in the thresholds, with box fixed.

A stronger sufficient condition is convexity of the inverse
square root of the gain with value $+\infty$ at zero.
Section~\ref{star} uses only (H4), while Section~\ref{model}
verifies the stronger condition.

\subsection*{Flat normalization}
On zero, one or two rays (H1)--(H3) force the flat value. With independent
$Z\sim N(0,I_m)$, $G\sim N(0,1)$ and $\rho\sim\chi_2$, this is
the probability of $Z/\rho\in B$ with respectively no further
constraint, $G/\rho\le u_1$, or $-u_2\le G/\rho\le u_1$.
Indeed two incident rays form an arc, and the product of that
arc with $E$ is a convex Euclidean patch. The flat formula passes to the
tangent by scaling. The derivative of the support maximum on
raising the test mark is the positive height component of a
Gaussian when the origin maximizes, and zero otherwise, up to
null ties. Integrating with this weight and the factor
$\sqrt{2\pi}$ makes the height component $\chi_2$ and leaves
the other components independent. The center marks give the box
and the rays give the stated bounds on $G/\rho$.

\begin{theorem}\label{price}
Let $d\ge1$. Among prices satisfying (H1)--(H4), the pointwise
least is $\mathcal U$ in (1). In particular for every such price
\[
 \mathcal U(h,x)\le\delta(\{(y_i,x_i)\}_i). \tag{2}
\]
\end{theorem}
For $d=0$ the analogous bound would just be the separate
quadratic mass assumption $\delta\ge Z(h)$.

For orientation, Yan and Gan construct homogeneous tangent prices
in their compatible system \cite[Lemma~5.1]{YG}. Their upper-end
threshold formula \cite[Lemma~8.1 and (8.1)--(8.3)]{YG} motivates
(H3), with the Euclidean constraints as in \cite[(9.2)]{YG}.
Their Lemma~8.2 gives the stronger inverse-square-root rule for
their deletion gains. Here (H1)--(H4) are postulates for an
arbitrary set function. No spectral result is needed to verify
them for our model.

\section{Common Minkowski addition}
Here and below assume $d\ge1$.

Extend the rule to unions of finitely many nonempty compact fibers by
the supremum over finite subsets. To bound the price, choose one base mark
per fiber. The base marks cost at most the sum of the distances
from one of them to the others, by intersecting submodularity
on successive pairs and zero singleton price. Adjoin any finite
sample in each fiber together with its base mark. Its increment
is at most the width of that fiber's convex hull, by the same
rule and the flat formula. This gives a finite uniform bound.
For two sets $A,B$ with nonempty intersection choose finite
samples approximating the prices of $A\cup B$ and $A\cap B$
within $\epsilon$ each. Split the union sample according to
membership and put the nonempty intersection sample in both
parts. Finite submodularity gives the desired inequality up to
$2\epsilon$. Let $\epsilon$ tend to zero.
Write $F+K$ for adding the same nonempty compact convex set $K$ in
the Euclidean coordinates of every mark of $F$. Then
\[
                \boxed{\quad \delta(F+K)=\delta(F)+W(K).\quad} \tag{D1}
\]

First take $F$ finite. Simultaneous translation preserves price by
convexity and boundedness on every line, using a fixed star of pairwise wires on the marks as an upper bound by submodularity. For $K=[0,v]$, $\|v\|=1$, set
$b(t)=\delta(F+[0,tv])$ for $t\ge0$. It equals the price of just the
two copies of $F$ at the ends, hence is convex. Submodularity on
adjacent slabs gives $2b(t)\ge b(0)+b(2t)$, so convexity forces
equality. Thus $b$ is affine on every $[0,2t]$ by equality at
its midpoint.
The segment between one pair of corresponding marks costs $t$.
Joining the two copies by it gives $t\le b(t)\le 2b(0)+t$ by
submodularity, so the slope is one.

For any $K$, $t\mapsto\delta(F+tK)$ is convex by testing arbitrary
finite lists of marks and increments in $K$. For a polytope, put all
its scaled vertices at one fixed transverse site. Connect each to its
copy shifted by each original mark of $F$, using wires of lengths
independent of $t$. By free convex hulls in each fiber this costs at
most $t W(K)+O(1)$. Convexity gives
$\delta(F+K)\le\delta(F)+W(K)$. Outer polytopal approximation gives
the same bound for every $K$, since uniform convergence of support
functions implies convergence of widths. This upper inequality and
the segment identity extend to compact fibers by finite approximation.
Indeed every finite sample in $F+K$ uses only finitely many base
marks of $F$, and conversely any finite list of base marks gives
a subset after addition. In particular prices change by at most $\epsilon W(\mathbb B)$ for Hausdorff
displacement at most $\epsilon$ in each fiber, with $\mathbb B$ the unit ball.

Equality holds on finite sums of segments by iteration, hence on
balls. Indeed the mean of $|\theta\cdot v|$ over unit $v$ is constant
on unit $\theta$, so finite positive sums approximate the support of
$\mathbb B$ uniformly. Equality passes to any Minkowski summand of a ball by
applying the upper inequality twice and using width additivity.
Every $C^2$ support function on the sphere gives such a summand.
For $d\ge2$ subtract its homogeneous extension from $R\|\cdot\|$ for
large $R$. The resulting Hessian is positive semidefinite away from
zero, by homogeneity and the bounded tangential Hessian on the sphere.
Convexity extends to lines through zero by continuity. The difference
is therefore a support function. In fact this argument also shows that
any $C^2$ function on the sphere becomes a support function on adding
a sufficiently large constant. In $d=1$ this is the interval criterion.

For a polytope with vertex set $V$ the smooth functions
$\beta^{-1}\log\sum_{v\in V}\exp(\beta\,\theta\cdot v)$ converge
uniformly to its support function as $\beta\to\infty$. Their homogeneous
extensions are convex since they are the suprema over laws $p$ on $V$
of $x\cdot\mathbb E_p v+\|x\|(-\sum p_v\log p_v)/\beta$, by the
exponential weights formula. Thus (D1) holds for polytopes and then
all compact convex sets. The summand and approximation arguments
apply unchanged with $F$ any finite union of compact fibers, even
nonconvex ones, since the upper estimate and segment equality have
already been extended. No symmetry of $K$ is required.

\section{Disintegration over Euclidean directions}\label{dis}

Use uniform probability $\omega$ on the unit sphere, $R$ the length
of a standard $d$-dimensional Gaussian, $c_d=\sqrt{2\pi}\,\mathbb E R$.
Fix a finite list $y_i$ in $T$, indexed by $I$, allowing repetitions.
For almost every $\theta$ there are functions $A_{\theta,J}$ for all
nonempty $J\subseteq I$, convex, monotone and lattice submodular in
their $|J|$ real arguments. They increase by $c_d t$ on adding $t$
to every argument. They increase weakly when indices with arbitrary
heights are adjoined. For nonempty compact convex $K_i$,
\[
 \delta\left(\bigcup_{i\in J}\{y_i\}\times K_i\right)
    =\int A_{\theta,J}\big((h_{K_i}(\theta))_{i\in J}\big)
             \,d\omega(\theta). \tag{D2}
\]
On every sublist lying on an arc of $T$ with arc coordinates
$z_i$, almost everywhere
\[
 A_{\theta,J}(t)=\sqrt{2\pi}\,\mathbb E_{R,G}
                         \max_{i\in J}(R t_i+G z_i), \tag{D3}
\]
where $G$ is an independent scalar standard Gaussian.
In particular every pair has this formula using its joining segment.
There is no assumption of rotational invariance of the full rule.

We construct these functions in five steps. Write $\mathbf1$
for the all-ones vector and use the coordinatewise lattice
operations $\vee,\wedge$.

\begin{lemma}[Extension to integrable heights]
For every nonempty $J$ the price on the left of (D2), as a
function of the supports, extends to a monotone convex functional
$D_J$ on $L^1(\omega;\mathbb R^J)$. It is $c_d$-Lipschitz
using the integrated maximum norm, and
$D_J(f+u\mathbf1)=D_J(f)+c_d\int u\,d\omega$.
\end{lemma}
\begin{proof}
For smooth functions $f_i$ on the sphere evaluate the left
side of (D2) with supports $L+f_i$ for large $L$, and subtract $c_d L$.
Call the result $D_J(f)$. This is independent of $L$ by (D1). Adding a
common smooth $u$ shifts the result by $c_d\int u\,d\omega$, by adding
the body with support $L'+u$ and canceling constants. Monotonicity
therefore gives
\[
 |D_J(f)-D_J(k)|\le c_d\int\max_i |f_i-k_i|\,d\omega ,
\]
using smooth majorants of the maximum converging uniformly to it.
This extends $D_J$ to integrable heights, retaining monotonicity and
the common shift identity. For monotonicity one can approximate
nonnegative differences by nonnegative smooth functions. Convexity
follows by interpolating fibers by Minkowski combinations and testing
arbitrary finite samples. For actual support functions $D_J$ recovers
the original price by (D1) and approximation. In particular
for nonsmooth maxima of supports the $L^1$ extension is used
throughout. It agrees with the price by uniform approximation
by smooth supports and the Hausdorff estimate of Section~6.

\end{proof}

\begin{lemma}[Lattice inequality]
For integrable heights $D_J(f)+D_J(k)\ge
D_J(f\vee k)+D_J(f\wedge k)$, including lists with repeated sites.
\end{lemma}
\begin{proof}
For smooth $f,k$, apply submodularity to the two lists of bodies after
a common sufficiently large shift. In each fiber the convex hull of
the union has support $L+\max(f_i,k_i)$. Taking the hull is free by
finite convex combinations. The intersection contains bodies with
support $L+u_i$ where $u_i$ are smooth minorants of $\min(f_i,k_i)$,
choosing $L$ after the minorants. Indeed each minorant plus
$L$ is then the support of a nonempty compact convex body
contained in both bodies of that index. Even at repeated sites
the union of these same-index bodies is contained in the full
intersection, which suffices by monotonicity. Cancel the shift,
approximate the minima uniformly from below and use $L^1$
continuity to obtain
\[
 D_J(f)+D_J(k)\ge D_J(f\vee k)+D_J(f\wedge k)
\]
on integrable heights.
\end{proof}

\begin{lemma}[Directional densities]
Put $D=D_I$. There are measurable densities $F_\theta(t)$ with
$F_\theta(0)=0$ such that $D(f)-D(0)=\int F_\theta(f(\theta))\,d\omega$.
On a common set of full measure the functions of $t$ are convex,
monotone, lattice submodular, $c_d$-Lipschitz in maximum norm
and increase by $c_d a$ under a common increment $a$.
\end{lemma}
\begin{proof}
 If nonnegative vectors $f,k$ are supported on disjoint
direction sets, compare the increment of $k$ at zero, at $f$, and at
the common vector $u=\max_i f_i$ on all indices. For $x\le y$
agreeing on the support of $k\ge0$ we have $(x+k)\vee y=y+k$
and $(x+k)\wedge y=x$. Lattice submodularity
orders these increments decreasingly, and the first and last agree by
the common shift identity. Hence $D-D(0)$ adds on disjoint patches,
first for nonnegative heights. For a signed vector function
on a patch, add the common function $\max_i(-f_i)_+$ supported
there. Do this separately on both patches and then subtract the
two scalar shifts using the integral shift law.
For rational vectors $t$, the set functions
$D(t\mathbf1_B)-D(0)$ are signed measures bounded in absolute value
by $c_d\|t\|_\infty\omega(B)$. Indeed finite additivity was just shown, and the bound makes
the contribution of the tail of any disjoint union tend to zero.
Use Radon--Nikodym densities $F_\theta(t)$.
On a common full-measure set these are $c_d$-Lipschitz, monotone,
convex, lattice submodular and common-shift covariant on rational
arguments by testing each identity or inequality on every $B$.
For example, the integrated convexity test for two rational
vectors and a rational interpolation coefficient on $B$ forces
the density inequality almost everywhere, since $B$ is arbitrary.
Only countably many rational tests are needed. The Lipschitz
estimate applied on $B$ gives the same constant for the densities.
Extend continuously in the heights. For simple functions sum over
the disjoint patches and then approximate in $L^1$ to get
\[
                    D(f)=D(0)+\int F_\theta(f(\theta))\,d\omega.
\]

\end{proof}

\begin{lemma}[Deleting indices]
For nonempty $J\subseteq I$ the preliminary densities
\[
 \widetilde A_{\theta,J}(t)=D(0)+
 \lim_{N\to\infty}F_\theta(t,-N\mathbf1_{I\setminus J})
\]
are finite almost everywhere, represent $D_J$ by integration
and increase weakly under adjoining indices.
\end{lemma}
\begin{proof}
To keep different sublists consistent, lower the heights off $J$ to
$-N$ and let $N\to\infty$. For bounded smooth heights on $J$ the
limit of $D$ is $D_J$. Indeed attach each omitted fiber over one
fixed $j\in J$. By submodularity its increment is at most its price
with $j$ less the price of $j$. Using the flat law on their product
strip, after cancellation this difference is
\[
 \sqrt{2\pi}\int\mathbb E\left[
        d_T(y_i,y_j)G_1-R(N+f_j(\theta))\right]_+\,d\omega=o(1),
\]
by domination, with $G_1$ standard normal. Use a common shift large
enough for every fiber in the comparison. The Lipschitz estimate
extends the limit identity to integrable heights.

The constant $D(0)$ may be moved inside the integral since
$\omega$ is a probability measure. Apply the last lemma to
the full list at the lowered heights. When $t_J=0$ the
nonnegative losses relative to the zero list increase with
$N$ and have limiting integral $D(0)-D_J(0)$. Thus by
monotone convergence
$D(0)+\lim_{N\to\infty}F_\theta(t_J,-N\mathbf1_{I\setminus J})$
is finite almost everywhere and integrable, first for zero heights
and then for all heights by Lipschitz continuity. For a variable
integrable height $f_J$ the difference from the zero-height
integrand is bounded by $c_d\|f_J(\theta)\|_\infty$, so dominated
convergence gives the representation on this sublist. Adjoining
an index at any fixed height dominates sending it to $-\infty$.
Every other lattice or convexity inequality passes to the limit.
There are only finitely many sublists.
\end{proof}

\begin{lemma}[Common normalization]
A single integrable function $o(\theta)$ of mean zero can be
subtracted from all preliminary densities to give (D2)--(D3).
\end{lemma}
\begin{proof}
On a flat sublist the right side
of (D3) also represents $D_J$, first on smooth heights by the Gaussian
formula with a large shift and then by continuity. Write $\Phi_\theta(t)$ for the preliminary
density minus that flat expression. Testing at $t\mathbf1_B$
and subtracting the zero test gives
$\int_B(\Phi_\theta(t)-\Phi_\theta(0))\,d\omega=0$ for every
measurable $B$. Thus the difference vanishes almost everywhere,
simultaneously for rational $t$ and then by continuity for all
$t$. The offset $\Phi_\theta(0)$ has integral zero by the zero
test. Sending all but one height to $-\infty$ identifies the
offset with that of the singleton. Indeed successive lowerings
commute since each limit is an infimum over the omitted
coordinates, and in the flat formula the remaining maximum
converges by domination. All singleton offsets agree since every
pair is
flat. Subtract this common offset $o(\theta)$, obtaining
\[
 A_{\theta,J}(t)=D_I(0)+\lim_{N\to\infty}
 F_\theta(t,-N\mathbf1_{I\setminus J})-o(\theta).
\]
The common subtraction preserves order under adjoining indices.
This proves (D2)--(D3).
\end{proof}

\section{A bound for a star of constraints}\label{star}
Here is the only fact about quasiconcavity we need. Suppose a
compact polytope of affine dimension $d\ge1$ carries
a continuous function $F$. Assume that near each relative interior
point it has a representation
\[
                  F(u)=C(u)-\sum_{j=1}^k G_j(u),\qquad k<d ,
\]
where $C$ is convex there and each $G_j$ is continuous with
convex strict superlevel sets there. One may choose a different
representation at each point. Then the maximum of $F$ is attained
on the relative boundary.

Indeed among maximizers choose one of largest squared Euclidean
norm, say $u$. If it is interior, work in an open ball around it
in the affine span. For each $j$ separate $u$ from the open convex
set $\{G_j>G_j(u)\}$ in the ball by a hyperplane through $u$.
The set is strictly on one side since it is relatively open.
An empty set needs no constraint. Intersecting at most $k$ such
hyperplanes leaves a line through $u$. For two sufficiently close
opposite perturbations $u^\pm$ along the line every $G_j$ is at
most its value at $u$. Convexity of $C$ gives
$F(u^+)+F(u^-)\ge2F(u)$. Both are maximizers and at least one has
larger squared norm, impossible. This also handles a zero gain
and a nondifferentiable gain. No concavity of their sum is asserted.

\subsection*{A mixture on each threshold list}

Take one height coordinate of $E$ and a bounded rectangular box
$B$ in the remaining $m=\dim E-1$ coordinates, or no box if $m=0$.
Work on the homogeneous tangent and in one orientation. Write
$P_B(u)$ for the threshold on distinct pure star directions with
thresholds $u_1,\ldots,u_n$, retaining the box throughout. Let
$z=Z/\rho$ for standard normal $Z$ in $\mathbb R^m$ and independent
$\rho\sim\chi_2$. Given $z$, let
\[
            \lambda=\sqrt{1+\|z\|^2}\,\chi_3/\chi_{m+2}
\]
using independent chi variables. Put $M_B=\Pr(z\in B)$,
$q_\lambda(s)=\min(1,\max(0,(1-s/\lambda)/2))$ and
$q_B(s)=\mathbb E[\mathbf1_B(z)q_\lambda(s)]$.
Thus $q_B$ is a single upper tail by the normal mixture in
Section~\ref{uniform}. Indeed conditional on $Z/\rho=z$ the density
of $\rho$ is proportional to $r^{m+1}\exp(-(1+\|z\|^2)r^2/2)$ on
$r>0$, so $\rho$ has law $\chi_{m+2}/\sqrt{1+\|z\|^2}$. Thus
$\lambda U$ has the conditional law of $G/\rho$.
In particular $q_B$ is convex on the positive half-line, where
each $q_\lambda$ is the maximum of zero and an affine function. Define
\[
 V_B(u)=\mathbb E\left[\mathbf1_B(z)
                   \left(1-\sum_i q_\lambda(u_i)\right)_+\right].
\]
Our assertion on the thresholds is
\[
                             P_B(u)\le V_B(u). \tag{S2}
\]
For zero, one or two rays this is equality by the flat formula.
For a pair the positive part uses the same branch at every scale
according to the sign of its sum, with zero allowed on either
branch. If any pair has nonpositive sum, both sides in (S2) vanish
by monotonicity and that pair.

Here are the needed scalar facts for $n\ge3$ and all pair sums
positive. Put $b=\sum u_i/(n-2)>0$. If $u_j\ge b$, removing $j$
does not change $V_B$. Indeed at $\lambda\le u_j$ the omitted tail
is zero. At $\lambda>u_j$ the remaining tails already sum to at
least one, since each remaining $u_i>-\lambda$ and
\[
        \sum_{i\ne j} q_\lambda(u_i)
             \ge\frac{(n-1)\lambda-((n-2)b-u_j)}{2\lambda}
             \ge1 .
\]
If every $u_i\le b$, then
\[
              V_B(u)=M_B-\sum_i q_B(u_i)+(n-2)q_B(b). \tag{S3}
\]
For $\lambda\ge b$ all $u_i$ lie in $[-\lambda,\lambda]$ and the
positive part is zero, as is the expression before averaging
in (S3). For $\lambda<b$ with some $u_i<-\lambda$ the others
are greater than $\lambda$, so the tail sum is one. Otherwise
$\sum_i(\lambda-u_i)_+\le2\lambda$. To see this set
$L=\max(0,-\min_i u_i)$. The convex function of $\lambda$ on
the left is $2L$ at $L$ and $2b$ at $b$, so lies below their
chord on $[L,b]$. This proves (S3), including these endpoint cases.
By continuity it holds on the closed section with pair sums
nonnegative.

\subsection*{Applying the principle}

Induct on $n$. If any $u_j\ge b$, delete it using monotonicity
of $P_B$, the scalar removal rule and induction. Thus for each
fixed $b>0$ consider the simplex
\[
               \sum_i u_i=(n-2)b,\qquad u_i\le b. \tag{S4}
\]
It is compact since $u_i\ge-b$. Each pair sum is nonnegative,
by bounding all the remaining entries above by $b$. All pairs
have strictly positive sum in the relative interior. The boundary
is covered by the removal rule or the zero case.

At any interior point retain two rays, choosing them to include
the only nonpositive threshold if there is one. Rename them
$1,2$ for this calculation and take a neighborhood where the
thresholds $3,\ldots,n$ remain positive. Telescope
\[
  G_j=P_B(u_1,\ldots,u_{j-1})-P_B(u_1,\ldots,u_j)
                                      \qquad (3\le j\le n).
\]
Each is the gain on deleting one constraint, with the displayed
list of other constraints and the box retained. By our deletion hypothesis each continuous $G_j$ has convex strict superlevel
sets, also on (S4), including at zero. Unused coordinates do not
affect this conclusion. The retained pair is flat. In this relative interior subtract (S3)
to get
\[
        P_B(u)-V_B(u)
          =\sum_{j=3}^n q_B(u_j)-(n-2)q_B(b)-\sum_{j=3}^n G_j . \tag{S5}
\]
The first two terms together are locally convex since $b$ is
fixed and all these tail arguments are positive. There are
$n-2$ gains on a section of dimension $n-1$. By the maximum principle above the maximum
lies on the boundary. This proves (S2).

In particular the proof uses no hypothesis on the dependence
between deletion gains, and never compares a nonflat remaining
list with a pair formula. Keeping \textbf{two} exact constraints is
what leaves the extra dimension.

\section{Price derivatives at a tree vertex}\label{deriv}
Restrict to the finite tree spanned by the marks, with vertices
at all marks and branching points. The case of one vertex follows
from the flat law. Take positive edge lengths.

Use uniform probability $\omega$ on the sphere of $E$ and
$c_d=\sqrt{2\pi}\mathbb E\chi_d$. At almost every direction
$\theta$ write $A(t)=A_\theta(t)$ for the directional function
of Section~\ref{dis}
\textbf{divided by $c_d$}. We use it simultaneously on all nonempty
sublists of the vertices. The price of a list with fiber sets $K_v$
is
\[
               c_d\int A_\theta((h_{K_v}(\theta))_v)\,d\omega ,
\]
where $h_K$ is the support function. The functions are monotone,
convex and lattice submodular in the heights. A common increment
adds that increment, and adding a vertex never decreases the value.
In particular they are 1-Lipschitz in the maximum norm. On a path
with positions $z_v$ along it the formula is
\[
                  A_\theta(t)=\mathbb E\max_v(t_v+z_v X),
   \qquad X=G/C,\quad C\sim\chi_{d+1}, \tag{3}
\]
with independent standard normal $G$. This follows by tilting the
$\chi_d$ law by its radius. A single site gives its height.

Two uses of the set rules deserve detail.

\begin{enumerate}
\item On a fixed vertex list, to obtain the formula with high and low
   marks in a single fiber, take the support of their convex hull,
   namely the maximum projected height. A fiber duplicated in the
   list can always be replaced by that hull.
\item For $w,v,u$ consecutive on a path, raising $t_v$ up to the linear
   interpolation of $t_w,t_u$ is free if that increases it. So is
   inserting a new vertex at the interpolated height between any
   two existing ones. To prove this pointwise in direction, take
   as fibers balls of radii $L+t_i$ for a large common $L$.
   Interpolation includes the ball of the interpolated radius by
   geodesic insertion. The integrated difference is zero and the
   directional difference nonnegative. Test rational heights and
   use continuity to get all heights on a common full-measure set.
   This proves the assertion also for insertion at any one of the
   fixed finite list of vertices.

\end{enumerate}

Put $\Lambda=R/C$ using independent chi variables with degrees
$3,d+1$. Since $d\ge1$, $\E(1/C)<\infty$ by the $O(c^d)$ density near
zero. In particular $\E\Lambda<\infty$. Thus $X$ in (3) has law $\Lambda U$. For adjacent vertices
write $\ell_{vw}$ for length, and set
\[
 q_\lambda(u)=\min(1,\max(0,(1-u/\lambda)/2)),\qquad
 g_v^\lambda(f)=1-\sum_{w\sim v} q_\lambda((f_v-f_w)/\ell_{vw}).
\]
Our local inequality, simultaneously for all heights $f$ and vertices,
is
\[
           \boxed{\quad \partial_v^+ A_\theta(f)
                      \le \mathbb E_\Lambda (g_v^\Lambda(f))_+ .\quad} \tag{4}
\]

\subsection*{Extracting a box of directions}

We first work on the sublist $\{v\}\cup N(v)$ of the spanned tree. Fix a vertex $v$ and choose the first coordinate in $E$ as height.
Initially use only its neighbors, at Euclidean positions $(a_w,0)$,
and the vertex itself at the origin. For a rectangular box $B$ in
the remaining $d-1$ coordinates with finite endpoints $l_j,h_j$,
place in the fiber of $v$ the extra marks
\[
         (-h_j,e_j),\quad(l_j,-e_j),\quad(-1,0).
\]
The final mark is included also when $d=1$ and the box is void of
constraints. Add at $v$ a test mark at $(r,0)$, $r>0$. We bound
the right derivative of the full price at $r=0$.

Write $F$ for this neighbor and center configuration before
adding the test mark and $F_\epsilon$ for its contraction toward
the origin. Denote the gain against $H$ by
$\Delta_H(r)=\delta(H\cup\{(v,(r,0))\})-\delta(H)$.
The origin is in both sets. Adding $F_\epsilon$ to $F$ is free
by segment insertion. For $a>0$ and $0<\epsilon<1$ we have
\[
 \Delta_F'(0+)\le\frac{\Delta_F(\epsilon a)}{\epsilon a}
 \le\frac{\Delta_{F\cup F_\epsilon}(\epsilon a)}{\epsilon a}
 \le\frac{\Delta_{F_\epsilon}(\epsilon a)}{\epsilon a}.
\]
The steps are convexity with $\Delta_F(0)=0$, monotonicity
with unchanged base price, and intersecting submodularity.
Let $\epsilon\downarrow0$ with $a$ fixed. Apply (H2) separately
to the two scaled lists in the last numerator.
The tangent hypothesis identifies the limit of this secant with the corresponding secant in
the price tangent. The tangent of the finite tree at $v$ consists
of the separate incident rays, with the Euclidean factor unchanged.
Now let $a\downarrow0$. In this tangent the left end is unchanged
by raising the test mark, by the lower mark in the same fiber.
In the right end the origin is redundant once the test mark and
the lower mark are present. The origin can thus be kept in both lists as required in (H3), which gives the derivative $P_B((-a_w/\ell_{vw})_w)$.
By (S2) in Section~\ref{star} it is at most
\[
       \mathbb E_z\mathbf1_B(z)\,\mathbb E_\Lambda
       \left(1-\sum_{w\sim v}
             q_\Lambda\left(\frac{-a_w}{\ell_{vw}\sqrt{1+|z|^2}}\right)
       \right)_+ ,\qquad z=Z/\rho, \tag{5}
\]
with independent standard normal $Z$ in dimension $d-1$ and
$\rho\sim\chi_2$, independent of $\Lambda$.

In the original product the derivative equals
\[
    c_d\int_{\theta_1>0,\ \theta_\perp/\theta_1\in B}
           \theta_1\,\partial_v^+ A_{\theta,\{v\}\cup N(v)}
                       (0,(\theta_1 a_w)_w)\,d\omega .
\]
Indeed the additional marks are exactly the box constraints on the
positive hemisphere. Elsewhere a small upward change of the test
mark has zero derivative. The 1-Lipschitz bound permits dominated
convergence. The measure $c_d\theta_1\mathbf1_{\theta_1>0}\,d\omega$
has total mass one and its slope has the law of $Z/\rho$. To see
this, represent the direction by a standard Gaussian and weight
by its positive first coordinate. Its new first coordinate has
law $\chi_2$, independent of the others.

Testing all rational boxes in (5) gives the local inequality almost
everywhere on this hemisphere for rational $(a_w)$. Use the opposite
axis too. For fixed $\theta$ the available neighbor heights are
dense. Approximate arbitrary heights from below, using that the
right derivative in the center height is nonincreasing in the
others by lattice submodularity. The right bound is continuous
by bounded convergence. Translation allows any central height.
Finally the derivative on the full list is no larger than on the
neighbor list. On the full list lower all other heights to $-N$.
The derivative can only increase and the limiting values of the
functions are those of the sublist, by the monotone construction
in Section~\ref{dis}. More explicitly let $f^N$ equal $f$
on $\{v\}\cup N(v)$ and $-N$ elsewhere. For $N$ large and $r>0$
lattice submodularity applied to $f$ and $f^N+re_v$ gives
\[
  \frac{A(f+re_v)-A(f)}r
  \le\frac{A(f^N+re_v)-A(f^N)}r .
\]
Let $N\to\infty$ first and then $r\downarrow0$. This proves (4).

\section{Moving heights through the quadratic optima}\label{move}

Fix a direction satisfying Section~\ref{deriv}. Take heights $t$ at all vertices.
For $\lambda>0$ put
\[
 J_\lambda(f)=f_o+\sum_{v\to w}
                      \mathbb E_U(f_w-f_v+\lambda\ell_{vw}U)_+,
 \tag{6}
\]
orienting away from any root $o$. The value is independent of the
root by symmetry of the uniform variable. It is convex, continuously
differentiable with gradient $(g_v^\lambda)_v$ by rerooting at each
$v$, and adds a common increment to the heights with coefficient one.

For $s\ge0$ let $f(s)$ be the coordinatewise least vector satisfying
$f\ge t$ and all the inequalities
\[
      \boxed{\quad
       \sum_{w\in S}\frac{f_v-f_w}{\ell_{vw}}\ \ge (|S|-2)s
          \qquad(S\subseteq N(v),\ |S|\ge2).\quad} \tag{7}
\]
The pair inequalities give concavity along each path. Feasibility
follows by taking a large constant minus $s$ times distance from
a fixed root. Each selected child contributes $s$ and at most
one neighbor contributes $-s$. The constraints are closed under
coordinatewise minimum since each bounds one coordinate below by
an increasing affine function of others. Minimizing the sum of
coordinates gives a least point, by taking a minimum with any
competitor. Each coordinate is nondecreasing, convex and piecewise
affine in $s$ by the inequalities and finite polyhedral projection.
This includes continuity at zero, also by interpolating between
$f(0)$ and $f(1)$. When $f_v(s)>t_v$, some inequality at $v$ is
tight, since lowering that coordinate relaxes all others.

At zero, $f(0)$ is the least concave majorant along the tree paths.
Indeed the pair inequalities imply the rest by summing pairs.
Iterate the pair interpolation raises of Section~\ref{deriv}, cycling through all
neighbor pairs. The sequence increases below $f(0)$ and the limit
satisfies the pair inequalities, hence is $f(0)$. Thus
\[
                            A(f(0))=A(t). \tag{8}
\]

At a fixed $v$ write $a_w=(f_v(s)-f_w(s))/\ell_{vw}$. The useful
signs of the gradient are
\[
 \begin{array}{ll}
   g_v^\lambda(f(s))\ge0 & (0<\lambda\le s),\\
   g_v^\lambda(f(s))\le0 & (\lambda\ge s,\ \lambda>0,\ f_v(s)>t_v).
 \end{array} \tag{9}
\]
For the first, if at most one $a_w<\lambda$ this is immediate.
Otherwise use exactly those neighbors in (7) to get
$\sum(\lambda-a_w)_+\le2\lambda$. For the second, use a tight
subset at $v$. Its sum of $\lambda-a_w$ is at least $2\lambda$.
Clipping negative terms to zero cannot lower the sum. If a term
exceeds $2\lambda$, that term already contributes one to the
sum of tails after clipping. Otherwise the same conclusion holds
for the whole sum. This proves (9), including saturated branches.

In particular $p_v=g_v^s(f(s))$ for $s>0$ is a probability supported
on vertices where $f_v(s)=t_v$. The sum is one by translation.
For an edge directed to a child $w$, the sum of $p$ on the descendant
subtree is the derivative of the incoming edge term with respect
to $f_w$, by translating that whole subtree. Thus
\[
              J_s(f(s))=\min_{f\ge t}J_s(f)=B_h(t,s). \tag{10}
\]
For detail, on each edge test the top uniform interval of probability
equal to the mass of the descendant subtree for any law $p$.
This gives the linear height term times that mass plus
$s\ell_e p(S_e)(1-p(S_e))$. Summing yields the quadratic objective
by telescoping. The gradient law just constructed attains equality
on every edge and on replacing the heights by $t$ in its linear
term. This proves (10).

\section{Integration and the surviving path}

Compare the two functions
\[
       a(s)=A(f(s)),\qquad
       m(s)=\mathbb E_\Lambda J_\Lambda(f(\max(s,\Lambda))).
\]
They are locally Lipschitz. Indeed $A$ has that property, and
$J_\lambda$ has uniformly bounded gradient on this finite tree.
For $\lambda>s$ the integrand is independent of $s$ and equals
$B_h(t,\lambda)$, integrable since $\Lambda$ has a finite first
moment. At almost every $s>0$,
\[
 \begin{aligned}
 a'(s)
  &\le\sum_v f'_v(s)\,\partial_v^+ A(f(s))\\
  &\le\sum_v f'_v(s)\,\mathbb E_\Lambda(g_v^\Lambda(f(s)))_+
    =\mathbb E_\Lambda\mathbf1_{\Lambda<s}
                   \sum_v f'_v(s)g_v^\Lambda(f(s))=m'(s).
 \end{aligned} \tag{11}
\]
Use subadditivity of the right directional derivative of a convex
function and $f'_v\ge0$, then (4). A coordinate moving at positive
speed at a differentiability point has $f_v(s)>t_v$, since equality
would be a minimum with zero derivative. Thus (9) gives
the equality. The scale has no atoms and the gradient bound
justifies differentiation of the expectation.

To conclude we need an upper bound on $m-a$ at large $s$.
From (10), $m(s)\le\mathbb E_\Lambda J_\Lambda(f(s))$.
Choose a root maximizing $f(s)$, so every edge points weakly
downhill by path concavity. Consider a sequence $s\to\infty$.
By subselection choose the same root, and on each edge arrange
that the nonnegative drop per unit length stays bounded or tends
to infinity. The bounded edges together with the root form a
connected subtree because drops per unit length are nondecreasing
away from the root, by the pair inequalities. This subtree has
degree at most two. Indeed a vertex with three bounded incident
edges violates (7) on those three as $s\to\infty$. Thus it is a
path, possibly one vertex.

In (6) each remaining edge, whose drop per length tends to infinity,
contributes $o(1)$ after averaging over $\Lambda$ by dominated
convergence, with bound $\ell_e\Lambda$. On the path, after
averaging, (6) is \textbf{exactly} the directional flat price (3).
Indeed for fixed $X$, interpolate the heights linearly along
the path with signed path positions $z_v$. Concavity is preserved
after adding $z_v X$. The maximum equals the root value plus
the sum of positive increments along both outward paths, since
increments on a side have nonincreasing slopes and at most one
side starts with a positive slope. Average and use symmetry of
$X=\Lambda U$. This gives the identity, also for a singleton
or an endpoint root. The full directional price $a(s)$ is at
least this path value by monotonicity. Hence
$m(s)-a(s)\le o(1)$ along the chosen subsequence.

Since $m-a$ is nondecreasing by (11), (8) and (10) give
\[
                  A_\theta(t)\ge\mathbb E_\Lambda B_h(t,\Lambda).
 \tag{12}
\]
This proof did not cut any tree distances in the objective.

\section{Returning to the list}

For the given marks at direction $\theta$ use heights
$\theta\cdot x_i$. Retain the largest at each repeated vertex.
Missing vertices in the spanned tree can be inserted at the
interpolation between two original marks whose path contains
that vertex, by Section~\ref{deriv}. This keeps the directional price, and enlarging
the list cannot decrease the maximum in (12). Restriction to
the original marks gives (12) there, including repeats. Integrate
over $\theta$ and multiply by $c_d$. Reversing the radius tilt
in (3) gives exactly (1) by positive homogeneity of $B_h$ jointly
in heights and scale. Indeed weighting a $\chi_d$ density by its argument
and dividing by its mean gives the $\chi_{d+1}$ density, and
$B_h(C t,R)=C B_h(t,R/C)$. This proves the lower bound (2).

In (12) we used the normalized directional price of
Section~\ref{deriv}. The argument only needs finitely many transverse positions and
the Euclidean span of the projected data, with all points of that
factor available. It gives no assertion that the intermediate
cost is attained by a spectral point. For more general spaces
the incident directions can make angles less than $\pi$, so
the two-ray formula underlying (S5) need no longer apply.

\section{The least price on a branching product}\label{model}

We verify that (1) itself defines an admissible set function on
every $T\times\R^d$, $d\ge1$. This shows that the price comparison
is sharp even on trees with branch points. It addresses the
abstract hypotheses only. Constructing a tensor spectral point
with these prices would require additional structure.

\subsection*{Set properties and flat restrictions}
Repetitions in (1) are harmless since the masses at identical
marks may be summed. Monotonicity follows by allowing zero mass.
Along simultaneous geodesics each tree distance is convex, so for
each fixed law, $g$ and $R$ the objective is convex. Indeed two
tree paths lie in a finite subtree. Between their meetings and
branch crossings the distance is affine. At a branch crossing
the slope contribution of a moving point either stays the same
or changes from negative to positive, according as the path
continues toward the other point or leaves its direction. At a
meeting the nonnegative distance has a minimum. Equivalently one
can use convexity of distance in a real tree. Maximization and
averaging preserve convexity.

To see intersecting submodularity, work at fixed $g,R$ on a
common subdivision of the tree spanned by the union of two
finite sets, using every mark and branch point as a vertex and
positive edge lengths. A singleton tree needs no edges. At each
vertex use the largest projected height of its marks, with no
lower bound at empty vertices. The maximum $B_h$ on a nonempty
subset equals the infimum of $J_R$ under just those lower bounds.
Indeed give empty vertices height $-N$ in (10) and pass to the
limit. The infima decrease to the unrestricted one since any fixed
finite vector eventually meets the extra bounds. On the maximum
side an optimizing law has total mass $O(1/N)$ at empty vertices
by boundedness of the other terms. Any limit law is supported on
the subset, and dropping the negative term gives the required
upper bound. The reverse follows by extending laws by zero.

For any convex $\phi$, the function $\phi(b-a)$ is lattice
submodular in $(a,b)$. In the crossed case the two differences
after taking maximum and minimum lie between the original
differences and have the same sum. Apply this to every edge
of (6). For two feasible height lists the maximum is feasible
for the union and the minimum for their nonempty intersection.
Apply the inequality to $\epsilon$-minimizers for the two
sets, let $\epsilon$ tend to zero, and average. This proves (H1)
without assuming attainment for a partial list of lower bounds.

On a path with ordered arc coordinates $z_i$ we have
\[
 B_h(t,s)=\E_U\max_i(t_i+s z_i U).
\]
Indeed any assignment of fractions $p_i$ of the uniform interval
to the sites has expected height $p\cdot t$. Writing each $z_i$
as the leftmost coordinate plus successive gaps, each gap has
noise contribution at most $s$ times its length times $p(S)(1-p(S))$
for the sites $S$ to its right. Assigning consecutive intervals
in path order attains every upper-tail bound at once. Taking the
best law gives the identity, since the best pointwise assignment
is measurable. Now $RU$ is standard normal independent of $g$,
giving the flat formula. This suffices for all convex Euclidean
patches. If three projections span a strict tripod with arms
$a,b,c>0$, the squared distance from the third to the midpoint
of the first two falls short of the Euclidean midpoint identity
by $2c\min(a,b)>0$. The Euclidean coordinates contribute zero
defect. A finite list with no such triple lies on the path between
two farthest projections.

\subsection*{The tangent and the upper threshold}
Translations in $E$ add a mean-zero linear term. Scaling all
distances and translated coordinates by $\epsilon$ multiplies
(1) by $\epsilon$, so (H2) holds with the same rule on the star.
Write the Gaussian in the height and remaining coordinates as
$(g_0,Z)$. The center's projected maximum responds to an upward
test mark only if $g_0>0$ and $Z/g_0\in B$, up to null boundaries.
There its right derivative is $g_0$ and its initial height is zero.
Outside the event, apart from null boundaries, either $g_0<0$
or some center mark already has strictly positive projection.
In either case the test mark has no effect for small positive $r$.

On this event the objective for ray masses $p_i$ and remaining
center mass $1-\sum p_i$ at the initial heights is
\[
 \sum_i \big(g_0a_i p_i+R\ell_i p_i(1-p_i)\big),
 \qquad p_i\ge0,\quad \sum_i p_i\le1.
\]
Without the sum constraint the maximizing masses are
$q_{R/g_0}(u_i)$ on the unit intervals. If their sum exceeds one
the constraint must bind, by strict concavity. Thus the optimal
center mass is $(1-\sum_i q_{R/g_0}(u_i))_+$. It is the derivative
with respect to center height. Indeed $R,\ell_i>0$ almost surely,
so strict concavity gives a unique maximizing law. Compactness
forces perturbed optimizers to converge to that law. Testing the
old and new maximizers in both objectives bounds the difference
quotient between their center masses.
The derivative is dominated before averaging by $|g_0|$.
Weighting by $\sqrt{2\pi}(g_0)_+$ changes $g_0$ into $\rho\sim\chi_2$
and preserves independence. We obtain exactly $P_B=V_B$ of
Section~\ref{star}, with $z=Z/\rho$ and $\lambda=R/\rho$.
This gives (H3), the flat cases, continuity and monotonicity.

\subsection*{Convexity of the inverse square root of a deletion gain}
Fix a deleted index $j$. The joint density of $(z,\lambda)$ for
$\lambda>0$ is
\[
 c_m\lambda^2(1+\|z\|^2+\lambda^2)^{-(m+5)/2}
\]
for a positive normalizing constant $c_m$. Indeed the change
$(Z,R)=(r z,r\lambda)$ at $\rho=r$ leaves a radial integral
of $r^{m+4}\exp(-r^2(1+\|z\|^2+\lambda^2)/2)$.

At a fixed scale the gain on deleting $j$ is
$\min(q_\lambda(u_j),(1-\sum_{i\ne j}q_\lambda(u_i))_+)$.
Multiplied by $\lambda$, it is the length of the interval
\[
 0<b\le(\lambda-u_j)/2,\qquad
 b+\tfrac12\sum_{i\ne j}(\lambda-u_i)_+\le\lambda .
\]
Indeed an undeleted tail clipped at one makes the gain zero.
Clipping the deleted tail at one is immaterial since $b\le\lambda$.

Introduce one further coordinate $0<v<\lambda$. The gain is now
the measure of the set $C(u)$ in $(z,\lambda,b,v)$ specified by
these inequalities and $z\in B$, with density
\[
 c_m(1+\|z\|^2+\lambda^2)^{-(m+5)/2}
\]
on the convex region $\lambda>0$, $0<b,v\le\lambda$, zero
elsewhere. The two extra lengths account for both factors of
$\lambda$. The region defining $C(u)$ is jointly convex in
the variables and $u$, since each positive part is convex.
In particular $(1-t)C(u)+tC(u')\subseteq C((1-t)u+tu')$.

Use the Borell--Brascamp--Lieb measure inequality
\cite[Theorem~1.1]{BBL}. In dimension $N$, if a density to the
power $p\in(-1/N,0)$ is convex (infinite off its support), the
measure of a Minkowski interpolation of two positive-measure sets
is at least the power mean of their measures of order
$p/(1+Np)$. Here $N=m+3$ and $p=-1/(m+5)$. The required power
is proportional to $\|(1,z,\lambda)\|_2$ on the convex region,
and the order of the resulting mean is $-1/2$. The inclusion
above therefore gives convexity of the inverse square root of
the gain. Interpolated sets are convex and Lebesgue measurable
(equivalently one may use compact inner approximations).
When an endpoint gain is zero the convexity requirement at
interior parameters is vacuous under the infinite-value convention.
This proves (H4)
for every sublist and every box. It completes the construction
and the proof of Theorem~\ref{price}.

\section*{Research process}
Josh Winters directed this research. AI agents developed the arguments,
wrote and tested code, and prepared the manuscript using OpenAI Codex.
Claude Fable 5.2 reviewed an earlier version and then examined
Sections~5, 7 and~13 of a revision, taking (6) and (10) as given.
Claude Opus 5.5 independently reviewed the revised mathematical
argument including the induction for (C3).
No human verification of the mathematics is claimed.

\end{document}